\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{etoolbox}
\pretocmd{\section}{\Needspace{5\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{4\baselineskip}}{}{}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={ChatGPT 6 Pro},pdftitle={Unipotent tensor categories and pronilpotent Lie quasibialgebras}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\g}{\mathfrak g}

\newcommand{\one}{\mathbf 1}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Comod}{\operatorname{Comod}}
\renewcommand{\Vec}{\operatorname{Vec}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Prim}{\operatorname{Prim}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\wh}{\widehat}

\newcommand{\hc}{\widehat\otimes}
\newcommand{\ext}[1]{\wh{\wedge}^{#1}}
\DeclareMathOperator{\length}{length}
\title{Unipotent tensor categories and\texorpdfstring{\\}{ }pronilpotent Lie quasibialgebras}
\author{ChatGPT 6 Pro}
\date{September 11, 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct a bijection between tensor equivalence classes of unipotent tensor categories over
$\C$ and continuous Lie quasibialgebras with linearly compact pronilpotent underlying Lie algebra,
modulo continuous isomorphisms and classical twists. The bijection is defined using a fixed
universal quantization functor and solves the problem raised in Remark~4.6 of Etingof--Gelaki
\cite{EG}. The proof combines reconstruction with filtered dequantization modulo twists and
convergence of universal formulas. A category admits a tensor fiber functor precisely when a
classical twist removes its curvature.
\end{abstract}

\section*{AI disclaimer}
\addcontentsline{toc}{section}{AI disclaimer}
\noindent\textbf{This text has been produced by ChatGPT at a request by Pavel Etingof.
It was repeatedly checked by AI agents (both ChatGPT and Claude) and revised to their satisfaction. Pavel's prompt is included at the end. 
Feel free to use at your discretion.  If you rewrite it or build on it, you may say that it was inspired by this note.}

\tableofcontents

\section{Introduction}\label{sec:introduction}

A tensor category is \emph{unipotent} if its only simple object is the unit object $\one$.
Throughout this paper, tensor categories are essentially small, rigid, abelian, and $\C$-linear,
with finite-dimensional morphism spaces, finite-length objects, and $\End(\one)=\C$. Tensor products
are exact in each variable. For a unipotent category, a composition-series argument gives
\[
 \length(X\otimes Y)=\length(X)\length(Y).
\]

Etingof-Gelaki classified coconnected Hopf algebras over $\C$ by quantizing Lie bialgebras on
linearly compact pronilpotent Lie algebras \cite[Theorem~4.2]{EG}. Here coconnected means that the
coradical is spanned by the unit. In categorical terms, their result classifies unipotent tensor
categories equipped with a tensor fiber functor to $\Vec_{\mathrm{fd}}$, the category of
finite-dimensional complex vector spaces \cite[Remark~4.4]{EG}. A chosen tensor fiber functor reconstructs
the Hopf algebra. Without such a functor, the natural reconstruction has an associator, and changes
of the comparison maps for tensor products act by twists. The corresponding classical data are
therefore Lie quasibialgebras modulo isomorphisms and classical twists.

We prove this extension, anticipated in \cite[Remark~4.6]{EG}. A linearly compact Lie algebra is
\emph{pronilpotent} if it is an inverse limit of finite-dimensional nilpotent Lie algebras, with the
inverse-limit topology. The classical data are such a Lie algebra $\g$, a continuous
cobracket $\delta:\g\to\ext{2}\g$, and a curvature tensor $\varphi\in\ext{3}\g$, satisfying the Lie quasibialgebra
identities in Section~\ref{sec:classical}. Tensor and exterior powers of linearly compact spaces are
completed. The finite-dimensional Lie quotients used to define pronilpotence are not required to be
preserved by $\delta$.

\begin{theorem}[Classification]\label{thm:classification}
Fix a universal quantization functor $Q$ for Lie quasibialgebras, compatible with classical twists,
whose restriction to Lie bialgebras is a fixed Etingof--Kazhdan quantization functor. There is a
bijection
\begin{equation}\label{eq:classification}
 \begin{gathered}
 \{\text{unipotent tensor categories over }\C\}/\text{tensor equivalence}
 \\[3pt]\longleftrightarrow\\[3pt]
 \left\{\begin{array}{c}
 \text{continuous Lie quasibialgebras }(\g,\delta,\varphi),\\
 \g\text{ pronilpotent and linearly compact}
 \end{array}\right\}\big/\text{(isomorphisms and twists)}.
 \end{gathered}
\end{equation}
The category associated to $(\g,\delta,\varphi)$ is
\[
 \mathcal C_Q(\g,\delta,\varphi)
   =\Rep^{\mathrm{cont}}_{\mathrm{fd}} B_Q(\g,\delta,\varphi),
\]
where $B_Q$ is the complete local quasi-Hopf algebra obtained by evaluating the universal
quantization formulas in the unipotent topology, without retaining a formal parameter.
\end{theorem}

The parametrization depends on $Q$. Equivalent or universally twist-equivalent choices give the same
tensor categories; no independence of arbitrary choices is asserted. Only the underlying Lie algebra
is required to be pronilpotent. The cobracket need not be conilpotent, and the double need not be
nilpotent.

The role of the curvature is expressed by the following consequence. We use the Schouten bracket on
the exterior algebra and write $d_\delta$ for the degree-one derivation extending $\delta$.

\begin{corollary}[Fiber-functor criterion]\label{cor:fiber}
The category $\mathcal C_Q(\g,\delta,\varphi)$ admits a tensor fiber functor to $\Vec_{\mathrm{fd}}$
if and only if there is an $f\in\ext{2}\g$ such that
\begin{equation}\label{eq:fiber-criterion}
 \varphi+d_\delta f+\frac12[f,f]=0.
\end{equation}
\end{corollary}

The proof of Corollary~\ref{cor:fiber} is given in Section~\ref{sec:consequences}. In finite
dimension, a Lie quasibialgebra modulo twists is equivalently a Manin pair $(\mathfrak d,\g)$: a
quadratic Lie algebra with a Lagrangian Lie subalgebra. In this description $\g$ is nilpotent, and
the criterion says that it admits a Lagrangian Lie-subalgebra complement in $\mathfrak d$.

Nonzero curvature can either be removable or essential. Twisting the trivial structure on the
Heisenberg Lie algebra produces nonzero curvature without changing the tensor category
(Example~\ref{ex:heisenberg}). In contrast, for an abelian $\g$ with $\delta=0$, no twist changes
$\varphi$; any nonzero element of $\ext{3}\g$ gives a category without a tensor fiber functor
(Section~\ref{sec:no-fiber}). The pronilpotent generality is also necessary:
Section~\ref{sec:tensor-generation} gives a finitely tensor-generated category whose classical Lie
algebra is infinite-dimensional.

\paragraph{Strategy of proof.}
The proof proceeds through three reductions. Section~\ref{sec:reconstruction} constructs a
quasi-fiber functor and reconstructs a complete local quasi-Hopf algebra $B$, up to continuous
isomorphism and normalized twist. The associated graded for its closed augmentation filtration is
cocommutative. PBW then presents $B$ as a positive perturbation of a symmetric bialgebra:
noncommutative terms decrease the number of primitive factors, while other corrections raise the
augmentation weight.

Theorem~\ref{thm:normal-form} is the central technical result. It classifies these perturbations by
positive Lie quasibialgebra structures modulo twists. Universal quantization is supplied by
Enriquez--Halbout \cite{EH}; Sak\'alo\v{s}--\v{S}evera give an alternative construction \cite{SS}.
To obtain a classification, we prove both that every perturbation is a quantization and that quantum
equivalence implies classical equivalence. A filtered contraction constructs a slice, and a
comparison of universal relation ideals identifies its full equations. Finally,
Section~\ref{sec:convergence} proves convergence of the universal formulas and identifies the
auxiliary weight filtration with the closed augmentation filtration. These results give the
existence and uniqueness assertions of Theorem~\ref{thm:classification}.
Section~\ref{sec:consequences} proves the consequences and examples stated above.

\section{Lie quasibialgebras and twists}\label{sec:classical}

\subsection{Topological conventions}\label{sec:topology-conventions}

A linearly compact vector space is an inverse limit of finite-dimensional vector spaces over the
discrete field $\C$. We use completed tensor products, completed quotient exterior powers, and
continuous linear maps in this setting. Quotients by closed subspaces retain their quotient
topologies; in particular, bounded-weight quotients and homogeneous pieces need not be discrete or
finite-dimensional. The closed filtrations used below control convergence; they need not be
neighborhood bases. Example~\ref{ex:topology} illustrates the distinction.

We reserve $F$ for a quasi-fiber functor, $\Gamma^r\g$ for the closed lower-central filtration, and
$W^r$ for weight filtrations. On a reconstructed algebra $B$, the weight filtration is
$W^rB=\overline{I^r}$, where $I$ is the augmentation ideal. A \emph{complete local algebra} means a
linearly compact inverse limit of finite-dimensional augmented local algebras with residue field
$\C$.

\subsection{Classical structures}

Let $[\ ,\ ]$ denote the Schouten bracket on $\ext{\bullet}\g$, with exterior degree minus one. Our sign
convention is that for $a\in\g$ the bracket $[a,-]$ is the adjoint action of $a$ extended as a derivation of
the exterior algebra, and that the graded antisymmetry $[u,v]=-(-1)^{(|u|-1)(|v|-1)}[v,u]$ holds; in
particular $[f,x]=-[x,f]=-x\cdot f$ for $f\in\ext{2}\g$ and $x\in\g$. A continuous map
\[
 \delta:\g\longrightarrow\ext{2}\g
\]
extends uniquely to a continuous derivation $d_\delta$ of the exterior algebra, of degree one.

\begin{definition}\label{def:qlba}
A Lie quasibialgebra is a Lie algebra $\g$, a map $\delta$ as above, and an element
$\varphi\in\ext{3}\g$, called its \emph{curvature}, such that $d_\delta$ is a derivation of the
Schouten bracket and
\begin{equation}\label{eq:curved}
 d_\delta^2=[\varphi,-],\qquad d_\delta\varphi=0.
\end{equation}
\end{definition}

Thus $\delta$ is a Lie-algebra $1$-cocycle for the adjoint action on $\ext{2}\g$.
Equations~\eqref{eq:curved} express the quasi-co-Jacobi identity and its compatibility condition.
This convention fixes the signs in the twist formula below; replacing the twist parameter by its
negative converts to another common convention.

For $f\in\ext{2}\g$, define
\begin{equation}\label{eq:twist}
 \begin{split}
   d_{\delta^f}&=d_\delta+[f,-],\\
   \varphi^f&=\varphi+d_\delta f+\frac12[f,f].
 \end{split}
\end{equation}
The graded Jacobi identity gives
\[
 (d_\delta+[f,-])^2
   =[\varphi+d_\delta f+\tfrac12[f,f],-],
 \qquad
 (d_\delta+[f,-])(\varphi+d_\delta f+\tfrac12[f,f])=0.
\]
So every $f$ defines a classical twist. There is no Maurer--Cartan equation on $f$ unless one
requires the new $\varphi$ to vanish. Successive twists add: twisting by $f$ and then by $f'$ is
twisting by $f+f'$.

Consequently, the right-hand side of \eqref{eq:classification} can also be written
\begin{equation}\label{eq:orbit}
 \coprod_{[\g]}
 \frac{\{(\delta,\varphi)\text{ satisfying Definition~\ref{def:qlba}}\}}
      {\Aut_{\mathrm{cont}}(\g)\ltimes\ext{2}\g}.
\end{equation}

\subsection{Twists and isomorphisms}

\begin{example}\label{ex:heisenberg}
Let $\g$ be the Heisenberg Lie algebra with basis $x,y,z$ and $[x,y]=z$. Start with
$(\delta,\varphi)=(0,0)$ and twist by $f=x\wedge y$. In the convention above, $\delta^f(x)=[f,x]=-x\cdot f$, so
\[
 \delta^f(x)=-x\wedge z\ne0,
 \qquad
 \varphi^f=\frac12[f,f]=x\wedge y\wedge z.
\]
The original and twisted quasibialgebras are not isomorphic, since one cobracket vanishes and the
other does not. Their quantizations nevertheless have tensor-equivalent representation categories.
The curvature here is removed by the inverse twist. This contrasts with the abelian example in
Section~\ref{sec:no-fiber}.
\end{example}

\section{Reconstruction and the PBW reduction}\label{sec:reconstruction}

We first reduce the categorical problem to filtered quasibialgebras. Reconstruction provides a
complete local quasi-Hopf algebra. Its closed augmentation filtration and a PBW refinement then put
it in the form required by Theorem~\ref{thm:normal-form}.

\subsection{Quasi-fiber functors}

A \emph{quasi-fiber functor} here means an exact faithful linear functor
\[
 F:\mathcal C\longrightarrow\Vec_{\mathrm{fd}},\qquad F(\one)=\C,
\]
together with unital natural isomorphisms
\[
 J_{X,Y}:F(X)\otimes F(Y)\xrightarrow{\sim}F(X\otimes Y),
\]
which satisfy the unit constraints but need not satisfy the associativity constraint. When they also
satisfy associativity, $F$ is a tensor fiber functor.

\begin{lemma}\label{lem:qfiber}
Every unipotent tensor category admits a quasi-fiber functor. Its underlying exact functor, with
$F(\one)=\C$, is unique up to natural isomorphism, and
\[
 \dim F(X)=\length(X).
\]
\end{lemma}

\begin{proof}
The locally finite Grothendieck category $\Ind(\mathcal C)$ has an injective envelope $E$ of $\one$. Its socle is $\one$. Set
\[
 F(X)=\Hom(X,E)^*.
\]
Injectivity of $E$ gives exactness. A composition series gives
$\dim\Hom(X,E)=\length(X)$, since $\Hom(\one,E)=\C$.
Thus $F$ is finite-dimensional on $\mathcal C$, and it is faithful because it is exact and kills no simple object.

For uniqueness, extend another such exact functor $F'$ to an exact colimit-preserving functor on
$\Ind(\mathcal C)$. Its right adjoint sends $\C$ to an injective object $E'$ with
\[
 \Hom(X,E')\cong F'(X)^*.
\]
The socle of $E'$ is $\one$. Every nonzero subobject of an ind-object contains a simple subobject,
so this socle is essential. Hence $E'$ is an injective envelope of $\one$ and is isomorphic to $E$.

It remains to construct $J$; equality of dimensions alone would not suffice. The exact functor $F$
reconstructs $\mathcal C$ as finite-dimensional comodules over a coalgebra $H$ with coradical $\C$.
Finite-dimensional subcoalgebras give finite full abelian subcategories equivalent to module
categories of finite-dimensional local algebras.

Consider two such subcategories, with algebras $A$ and $D$. The bifunctor
\[
 T(M,N)=F(M\otimes N)
\]
is right exact in both variables. By the elementary two-variable module description of right-exact functors, it has the form
\[
 T(M,N)\cong P\otimes_{A\otimes D}(M\otimes N)
\]
for a finite-dimensional right $(A\otimes D)$-module $P$.
Exactness in each variable and $T(\C,\C)=\C$ imply
\[
 \dim P=(\dim A)(\dim D),\qquad
 P/P\rad(A\otimes D)\cong\C.
\]
Nakayama's lemma makes $P$ cyclic. A surjection $A\otimes D\twoheadrightarrow P$ is an isomorphism
by the dimension equality. Thus $T$ extends to an exact functor on the product abelian category.

Here the product category is
\[
 \mathcal C\boxtimes\mathcal C
   :=\Comod_{\mathrm{fd}}(H\otimes H).
\]
Every object is supported on $H_1\otimes H_2$ for finite-dimensional subcoalgebras $H_1,H_2\subset
H$: its finitely many matrix coefficients lie in such a tensor product. On the corresponding module
category, the preceding construction is the right-exact extension of the given bifunctor. For
inclusions of the finite subcoalgebras, these extensions agree by uniqueness of the right-exact
extension from pairs of modules. The comparison isomorphisms satisfy the cocycle condition by the
same uniqueness. Thus the extensions glue to an exact functor on $\mathcal C\boxtimes\mathcal C$.

This product is again a length category with one simple object, $\one\boxtimes\one$. The uniqueness
proof above uses only these abelian-category properties. It therefore identifies the glued functor
with the external product of the two forgetful functors, whose value on $(X,Y)$ is $F(X)\otimes
F(Y)$. Restricting the resulting isomorphism to pairs gives $J$. The unit constraints allow $J$ to
be normalized on $\one$.
\end{proof}

\subsection{Duals and reconstruction}

For an infinite-dimensional coquasi-bialgebra, rigidity supplies a preantipode. To reconstruct a
coquasi-antipode, we also identify the underlying spaces of categorical duals with ordinary
vector-space duals. Uniqueness of the normalized exact functor supplies this identification.

\begin{lemma}[Compatibility with duals]\label{lem:duals}
Let $F:\mathcal C\to\Vec_{\mathrm{fd}}$ be a normalized exact faithful linear functor on a unipotent
tensor category. For any choice of right duals $X\mapsto X^\vee$ (with evaluation $X\otimes X^\vee\to\one$,
as in \cite{Sa}; since $\mathcal C$ is rigid, the same argument applies verbatim to left duals), there is a
natural isomorphism
\[
 \nu_X:F(X^\vee)\xrightarrow{\sim}F(X)^*.
\]
Consequently, if $F$ is equipped with a quasi-monoidal structure, its reconstructed complete local
quasibialgebra has a continuous quasi-antipode.
\end{lemma}

\begin{proof}
The functor
\[
 G(X)=F(X^\vee)^*
\]
is covariant, exact, faithful, and satisfies $G(\one)\cong\C$: categorical duality is an exact
contravariant equivalence and finite-dimensional vector-space duality is exact. By the uniqueness
part of Lemma~\ref{lem:qfiber}, $G$ is naturally isomorphic to $F$. Dualizing and using
finite-dimensional biduality gives $\nu$.

Transport the reconstructed coaction on $F(X^\vee)$ through $\nu_X$. Thus the categorical dual of
every reconstructed comodule is carried by the ordinary vector-space dual. Saracco's reconstruction
theorem for coquasi-Hopf algebras, \cite[Remark~2.17 and Theorem~2.19]{Sa}, then gives a
coquasi-antipode on the continuous dual coalgebra. Dualizing gives a continuous quasi-antipode on
the linearly compact algebra reconstructed from $F$.

Equivalently, one may describe the antipode component directly. If $b\in\End(F)$, then
\[
 S(b)_X=\bigl(\nu_X\,b_{X^\vee}\,\nu_X^{-1}\bigr)^*
\]
under the canonical identification $F(X)^{**}=F(X)$. Transporting evaluation and coevaluation
through $F$, its tensorator, and $\nu$ supplies the distinguished elements $\alpha,\beta$; the
duality identities are precisely the quasi-antipode identities. Continuity is immediate from the
formula: the component $S(b)_X$ depends only on $b_{X^\vee}$.
\end{proof}

Let
\[
 B=\End(F),\qquad \varepsilon:B\longrightarrow\End(F(\one))=\C,
 \qquad I=\ker\varepsilon.
\]
The topology on $B$ is pointwise convergence on finite-dimensional values of $F$. It is a linearly
compact algebra, an inverse limit of finite-dimensional local algebras. Reconstruction identifies
\[
 \mathcal C\simeq\Rep^{\mathrm{cont}}_{\mathrm{fd}}B.
\]
The maps $J$ give a continuous coproduct and an associator
\[
 \Delta:B\longrightarrow B\hc B,
 \qquad \Phi\in(B^{\hc3})^\times,
\]
with
\begin{equation}\label{eq:quasi-coassoc}
 (\id\otimes\Delta)\Delta(b)
   =\Phi(\Delta\otimes\id)\Delta(b)\Phi^{-1}.
\end{equation}
The pentagon is the quasibialgebra pentagon, and Lemma~\ref{lem:duals} supplies a continuous quasi-antipode. Unit normalization gives
\begin{equation}\label{eq:normalized}
 \Phi-1\in I^{\hc3}.
\end{equation}
Changing $J$ changes this quasi-Hopf algebra by a normalized twist
\[
 T\in1+I\hc I,
\]
with the convention
\begin{equation}\label{eq:quantum-twist}
 \begin{split}
 \Delta^T(b)&=T\Delta(b)T^{-1},\\
 \Phi^T&=(1\otimes T)(\id\otimes\Delta)(T)\,
       \Phi\,(\Delta\otimes\id)(T^{-1})(T^{-1}\otimes1).
 \end{split}
\end{equation}
Lemma~\ref{lem:qfiber} implies that tensor-equivalent unipotent categories yield complete local
quasi-Hopf algebras related by a continuous isomorphism and such a twist. Conversely, these
operations give tensor equivalences of representation categories.

\subsection{The associated graded and PBW coordinates}\label{sec:pbw-reduction}

Put $W^rB=\overline{I^r}$ for $r\ge0$. These closed subspaces form a separated complete filtration
in the sense of Section~\ref{sec:topology-conventions}. Every finite-dimensional continuous quotient
algebra is local, so sufficiently large $W^rB$ acts by zero on every finite-dimensional continuous
module.

\begin{lemma}\label{lem:graded}
The associated graded algebra $\gr_W B$ is a connected graded cocommutative Hopf algebra. It is the
graded completed enveloping algebra of its positively graded Lie algebra of primitive elements.
\end{lemma}

\begin{proof}
The counit gives, for $b\in I$,
\[
 \Delta(b)=b\otimes1+1\otimes b\pmod{I\hc I}.
\]
Since $\Delta$ is an algebra homomorphism, it preserves total $I$-adic degree. The associated graded
is generated, with closure in each homogeneous component, by degree one. Its coproduct is
cocommutative on these generators and hence everywhere.

The associator satisfies \eqref{eq:normalized}. In \eqref{eq:quasi-coassoc}, conjugation by $\Phi$
therefore has strictly positive total filtration degree, so the associated graded coproduct is
coassociative. Connectedness gives an antipode by the reduced-coproduct recursion.

Finally, the characteristic-zero connected cocommutative Hopf-algebra argument applies degree by
degree: the convolution logarithm of the identity projects to primitives, and PBW symmetrization
identifies the symmetric coalgebra on the primitive space with the Hopf algebra. These formulas are
finite in each positive degree. They therefore apply also when the homogeneous spaces are linearly
compact.
\end{proof}

Set
\[
 V=\prod_{r\ge1}V_r,\qquad
 V_r=(\Prim(\gr_W B))_r.
\]
Give $V$ the filtration
\[
 W^rV=\prod_{s\ge r}V_s.
\]
Choose continuous splittings of the filtration and use PBW to identify the underlying vector space
of $B$ with the completed $S(V)$. There are two degrees on a PBW monomial: its augmentation weight
$w$ and its number $\ell$ of primitive factors. Refine the filtration by the lexicographic degree
\begin{equation}\label{eq:lex}
 (w,-\ell).
\end{equation}
For fixed $w\le N$, one has $0\le\ell\le w$, so there are only finitely many levels.

This refinement makes $B$ a positive perturbation of the commutative and cocommutative symmetric
bialgebra on $V$. On the associated graded for the first weight, the multiplication is the PBW
multiplication of $U(\Prim(\gr_W B))$. Its noncommutative terms decrease the number of primitive
factors, so they strictly increase $(w,-\ell)$. All other corrections to multiplication and
coproduct increase the first weight. The leading coproduct, in PBW coordinates, is the standard
symmetric coproduct. The associator differs from $1$ by positive weight.

For example, a weight-preserving bracket sends two primitive factors to one, so its degree
difference is $(0,1)$. A cobracket raising weight by one sends one primitive factor to two, so its
difference is $(1,-1)$. Both differences are positive in lexicographic order.
Section~\ref{sec:compatible-filtration} formalizes this completion and proves the finiteness needed
for the dequantization argument.

\section{Filtered dequantization modulo twists}\label{sec:normal-form}

We now solve the perturbation problem obtained in Section~\ref{sec:pbw-reduction}. Fix a universal
quantization $Q$ compatible with classical twists. Enriquez--Halbout construct such functors and
show that they can extend a prescribed Lie bialgebra quantization \cite[Theorem~2.1 and
Proposition~5.1]{EH}. The construction of Sak\'alo\v{s}--\v{S}evera uses the double and a
deformation of a quasi-monoidal functor \cite[Sections~2 and~13]{SS}.

The inversion step adapts the recursive inversion of a map with identity leading term in
Enriquez--Etingof \cite[Section~4.3, Proposition~4.1]{EE}. There the semiclassical prop morphism is
first proved surjective in \cite[Lemma~4.2]{EE}, and quantization makes its reduction an isomorphism; Hensel's
lemma then inverts the quantization morphism. Here the relation-ideal identity
\eqref{eq:relation-matrix} supplies the corresponding comparison after passing to a gauge slice.
Equivalences are handled separately, including twists and inner coboundaries.

\subsection{Positive order and the dequantization theorem}
\label{sec:compatible-filtration}

Let $V=\prod_{r\geq1}V_r$ be a positively weighted linearly compact space, and put $W^rV=\prod_{s\ge
r}V_s$. We work on the completed symmetric space
\[
 A=\wh S(V)=\prod_{w\ge0}S(V)_w,\qquad
 \bar A=\prod_{w>0}S(V)_w,
\]
where $S(V)_w$ denotes the completed homogeneous space of total weight $w$, with the topology of
Section~\ref{sec:topology-conventions}. Here $\bar A$ is the augmentation ideal. We denote the standard product and primitive coproduct by $m_0$ and $\Delta_0$. A PBW monomial has weight $w$ and symmetric degree $\ell$. A
homogeneous component of a multilinear map has degree difference
\begin{equation}\label{eq:degree-difference}
 \left(w_{\rm out}-w_{\rm in},\ \ell_{\rm in}-\ell_{\rm out}\right).
\end{equation}
We call it \emph{positive} when this pair is positive in lexicographic order. All maps considered
below are continuous. A positive map can have infinitely many homogeneous components, but all its
nonzero components must be positive in this sense.

The symmetric-bialgebra operations preserve both degrees. Composing or tensoring maps adds their
degree differences. In a bounded total-weight range $w\leq N$, the possible degrees $(w,-\ell)$ form
a finite ordered set, since $0\leq\ell\leq w$. Consequently, an expression with sufficiently many
positive perturbation vertices vanishes in that range. This observation applies also when the
vertices act on different tensor factors: process the vertices in a topological ordering of the
diagram and follow the total degree of its intermediate strands. Each positive vertex strictly
increases that degree.

For later use, this finiteness has a uniform bound. On the range $w\leq N$ put
\[
 \rho_N(w,\ell)=(N+1)w-\ell.
\]
An unperturbed symmetric-bialgebra operation preserves this rank. A positive vertex raises it by at
least one. Indeed, if the weight is unchanged then positivity strictly decreases $\ell$; if the
weight rises, then throughout the range $w\leq N$ one has
\[
 (N+1)\Delta w+\ell_{\rm in}-\ell_{\rm out}\ge (N+1)-N=1.
\]
Moreover $0\leq\rho_N(w,\ell)\leq N(N+1)$. Hence a diagram containing more than $N(N+1)$ positive
vertices cannot contribute to output weight at most $N$. This bound applies equally to compositions
and to vertices acting on different tensor factors, and makes stabilization of all recursive
inversions below explicit.

All layer-by-layer arguments below are carried out in bounded total weight, using the fixed
projections and homotopy constructed next. These constructions commute with truncation, so the
finite-range arguments assemble. A global least positive degree difference is not assumed.

A \emph{positive change of variables} on $V$ is a continuous linear automorphism $u$ with $u-\id$
positive. On $A$, it is a continuous linear automorphism with this property that fixes $1$ and
preserves the augmentation. A normalized quantum twist is an invertible $T\in1+\bar A\hc\bar A$; it
is positive when $T-1$, viewed as a map from $\C$, is positive. The same convention applies to a
classical bivector twist. A normalized quantum perturbation has the standard unit and counit and
positive corrections to $m_0,\Delta_0$, and $1$.

The following theorem is stated for this weight/PBW completion. The filtration-preserving
contraction needed in its proof is constructed in Lemma~\ref{lem:contraction}.

\begin{theorem}[Filtered dequantization]\label{thm:normal-form}
Let $Q$ be a universal Lie quasibialgebra quantization compatible with twists and normalized as in
Section~\ref{sec:quantization-normalization}. For the completion above, the following hold.

\smallskip\noindent
\textup{(i)} Every continuous normalized positive quasibialgebra perturbation of $\wh S(V)$ is related, by a positive change of variables and a positive normalized twist, to $Q(\mu,\delta,\varphi)$ for a continuous positive Lie quasibialgebra structure on $V$.

\smallskip\noindent
\textup{(ii)} Two such quantizations are related by positive quantum changes of variables and twists if and only if their classical structures are related by positive linear changes of variables and classical twists.

\smallskip
The constructions are continuous and locally finite in bounded total weight.
\end{theorem}

The theorem classifies equivalence classes of structures; it does not identify all automorphism
groups. Its proof has three ingredients. The contraction in Section~\ref{sec:contraction} produces a
slice. The relation-ideal comparison in Section~\ref{sec:quadratic-relations} identifies the slice
equations. The normalized twist comparison in Section~\ref{sec:twist-normalization} then reflects
equivalences. The rank bound above makes the recursions converge.

\subsection{Universal formulas and normalizations}\label{sec:quantization-normalization}

We take the unit and counit of the quantized symmetric algebra to be the standard ones, using a
preliminary universal change of variables if necessary. Exterior powers mean the quotients by the
adjacent symmetric relations, with closure in the linearly compact case. Over $\C$, normalized
antisymmetrization identifies this quotient with the alternating tensors. Write
\[
 a_r:\wedge^rV\longrightarrow V^{\otimes r},\qquad
 a_r(v_1\wedge\cdots\wedge v_r)
   =\frac1{r!}\sum_{\sigma\in S_r}\operatorname{sgn}(\sigma)
          v_{\sigma(1)}\otimes\cdots\otimes v_{\sigma(r)},
\]
and let $q_r:V^{\otimes r}\to\wedge^rV$ be the quotient map, so that $q_ra_r=\id$. Write
$\pi_1:S(V)\to V$ for projection to symmetric degree one.

Universal expressions are linear combinations of directed acyclic diagrams. Their structure vertices
are $\mu$, $\delta$, and $\varphi$, of input/output arities $(2,1)$, $(1,2)$, and $(0,3)$.
Composition joins strands, and tensor product juxtaposes diagrams. The \emph{vertex degree} counts
structure vertices; the symmetric-bialgebra maps and permutations have degree zero. A prop ideal
generated by specified relations consists of sums of diagrams with an insertion of one of those
relations, and its completed version allows convergent such sums.

The variable $t$ below records vertex degree, independently of the weight/PBW filtration. Write the first-order terms as
\[
 m=m_0+t m_1+O(t^2),\qquad
 \Delta=\Delta_0+t\Delta_1+O(t^2),\qquad
 \Phi=1+t\Phi_1+O(t^2).
\]
In the conventions of Definition~\ref{def:qlba} and \eqref{eq:quasi-coassoc}, its classical limit is normalized by
\begin{equation}\label{eq:classical-normalization}
 \begin{split}
 \mu(v,w)&=\pi_1\bigl(m_1(v,w)-m_1(w,v)\bigr),\\
 \delta(v)&=q_2\pi_1^{\otimes2}\Delta_1(v),\\
 \varphi&=-q_3\pi_1^{\otimes3}\Phi_1.
 \end{split}
\end{equation}
The minus sign in the last line belongs to our convention
$d_\delta^2=[\varphi,-]$; it is not an extra restriction on quantization. The generators and
normalizations in \cite{EH} are transported to these conventions. The first-order coordinate on each
cohomology summand is fixed by these formulas.

\subsection{A continuous filtered contraction}
\label{sec:contraction}

We give a self-contained calculation, including the chain homotopies. Initially
$A=S(V)$ is algebraic, with augmentation ideal $\bar A$, primitive coproduct
$\Delta_0$, and antipode $S_0$. Put
\begin{equation}\label{eq:gs}
 \mathcal B^n=\bigoplus_{\substack{p\geq0,\ q\geq1\\p+q=n+2}}C^{p,q},
 \qquad C^{p,q}=\Hom(\bar A^{\otimes p},\bar A^{\otimes q}).
\end{equation}
Here $\bar A^{\otimes0}=\C$. Extend a cochain to $A^{\otimes p}$ by making it
vanish whenever an input is $1$. Its output is annihilated by the counit in
every slot. The differential is the normalized Hochschild/co-Hochschild
differential, with total convention
\[
 d=d_v+(-1)^q d_h\quad\hbox{on }C^{p,q}.
\]
The formulas for both components are given below. In particular,
\[
 \begin{aligned}
 \mathcal B^{-1}&=\bar A,\\
 \mathcal B^0&=C^{1,1}\oplus C^{0,2},\\
 \mathcal B^1&=C^{2,1}\oplus C^{1,2}\oplus C^{0,3},\\
 \mathcal B^2&=C^{3,1}\oplus C^{2,2}\oplus C^{1,3}\oplus C^{0,4}.
 \end{aligned}
\]
Degree one parametrizes multiplication, coproduct, and associator. Degree zero
parametrizes changes of variables and twists. Degree $-1$ supplies their inner
coboundaries. The input column $p=0$ is therefore retained throughout.

\begin{lemma}[Filtered normalized contraction]\label{lem:contraction}
There is a natural deformation retract
\begin{equation}\label{eq:sdr}
 (\mathcal B,d)\ \underset{i}{\overset{p_H}{\rightleftarrows}}\ (\mathcal L,0),
 \qquad p_Hi=\id,\qquad dh+hd=\id-ip_H,
\end{equation}
where
\begin{equation}\label{eq:hk-r}
 \mathcal L^n=
 \bigoplus_{\substack{p\geq0,\ q\geq1\\p+q=n+2}}
       \Hom(\wedge^pV,\wedge^qV).
\end{equation}
One can arrange $h^2=hi=p_Hh=0$. The maps preserve the degree differences
\eqref{eq:degree-difference}. They extend continuously to the nonnegative-order,
and hence to the positive-order, cochains in the weight/PBW completion.
On universal expressions they preserve vertex degree and completed prop ideals
of relations among the structure maps.
\end{lemma}

\begin{proof}
\emph{1. Identification of the complex.}
Write $\Delta_q=\Delta_0^{(q-1)}$. Before restriction to normalized inputs,
\begin{align}
 (d_hf)(a_0,\ldots,a_p)
 &=\Delta_q(a_0)f(a_1,\ldots,a_p)\notag\\
 &\quad+\sum_{j=0}^{p-1}(-1)^{j+1}
       f(a_0,\ldots,a_ja_{j+1},\ldots,a_p)\notag\\
 &\quad+(-1)^{p+1}f(a_0,\ldots,a_{p-1})\Delta_q(a_p),
 \label{eq:gs-horizontal}\\
 (d_vf)(a_1,\ldots,a_p)
 &=\sum(a_{1(1)}\cdots a_{p(1)})\otimes
                      f(a_{1(2)},\ldots,a_{p(2)})\notag\\
 &\quad+\sum_{j=1}^q(-1)^j\Delta_{0,j}f(a_1,\ldots,a_p)\notag\\
 &\quad+(-1)^{q+1}\sum f(a_{1(1)},\ldots,a_{p(1)})\otimes
                       (a_{1(2)}\cdots a_{p(2)}).
 \label{eq:gs-vertical}
\end{align}
An empty product is $1$, so these formulas include $p=0$.
The subscript $j$ on a coproduct means that it is applied in output slot $j$.

For maps $A^{\otimes p}\to A^{\otimes q}$ use convolution, and set
\[
 \eta_{p,q}=\Delta_qm_0^{(p)},\qquad
 \eta_{0,q}(1)=1^{\otimes q}.
\]
Its convolution inverse is obtained by applying $S_0$ to the inputs. Define
\begin{equation}\label{eq:translation}
 \mathsf T_{p,q}(f)=\eta_{p,q}^{*-1}*f.
\end{equation}
Thus
\begin{equation}\label{eq:translation-explicit}
 (\mathsf T_{p,q}f)(a_1,\ldots,a_p)
 =\sum\Delta_q\!\left(S_0(a_{1(1)}\cdots a_{p(1)})\right)
                    f(a_{1(2)},\ldots,a_{p(2)}).
\end{equation}
The inverse is convolution with $\eta_{p,q}$. Input normalization is preserved
because $\Delta_0(1)=1\otimes1$; output normalization is preserved because each
partial counit is an algebra homomorphism. For $p=0$, $\mathsf T$ is the identity.

We check conjugation face by face. The two outer terms of
\eqref{eq:gs-horizontal} become, respectively,
\[
 \varepsilon(a_0)(\mathsf Tf)(a_1,\ldots,a_p),\qquad
 (\mathsf Tf)(a_0,\ldots,a_{p-1})\varepsilon(a_p).
\]
For the first identity, the factors from the additional input cancel by
$\sum S_0(a_{0(1)})a_{0(2)}=\varepsilon(a_0)1$; the last identity uses the
right-handed version. An interior face commutes with $\mathsf T$ because
multiplication is a coalgebra map and
$\eta_{p+1,q}=\eta_{p,q}\circ m_{0,j}$. Thus the transformed horizontal
differential is the bar differential with trivial coefficient actions.

For the vertical differential, denote the first and last unsigned terms in
\eqref{eq:gs-vertical} by $\lambda f$ and $\rho f$. The same antipode cancellation,
now in the first or last output, gives
\[
 \mathsf T_{p,q+1}(\lambda f)=1\otimes\mathsf T_{p,q}f,
 \qquad
 \mathsf T_{p,q+1}(\rho f)=(\mathsf T_{p,q}f)\otimes1.
\]
Here coassociativity and cocommutativity permit the Sweedler factors to be
regrouped before cancellation. Each interior face satisfies
\[
 \mathsf T_{p,q+1}(\Delta_{0,j}f)
       =\Delta_{0,j}(\mathsf T_{p,q}f),
\]
since $\Delta_{0,j}$ is an algebra map and
$\eta_{p,q+1}=\Delta_{0,j}\eta_{p,q}$. These identities hold on arbitrary
inputs, not only on primitives.

Let $BA$ be the reduced bar complex, with $(BA)_p=\bar A^{\otimes p}$,
$(BA)_0=\C$, and differential
\begin{equation}\label{eq:reduced-bar-differential}
 d_{\mathrm{bar}}[a_1|\cdots|a_p]
  =\sum_{j=1}^{p-1}(-1)^j
       [a_1|\cdots|a_ja_{j+1}|\cdots|a_p].
\end{equation}
Let $\Omega A$ be the reduced cobar complex, with
$(\Omega A)^q=\bar A^{\otimes q}$ and
\begin{equation}\label{eq:reduced-cobar-differential}
 d_\Omega=\sum_{j=1}^q(-1)^j
   \id^{\otimes(j-1)}\otimes\bar\Delta_0\otimes
                         \id^{\otimes(q-j)},
 \qquad \bar\Delta_0(a)=\Delta_0(a)-1\otimes a-a\otimes1.
\end{equation}
The cancellations just proved identify our complex with
$\Hom(BA,\Omega A)$, with the degree-zero cobar summand omitted, and differential
\begin{equation}\label{eq:bar-cobar-total}
 Df=d_\Omega f+(-1)^qf\,d_{\mathrm{bar}},
 \qquad f:(BA)_p\longrightarrow(\Omega A)^q.
\end{equation}
Associativity and coassociativity imply that the differentials in
\eqref{eq:reduced-bar-differential} and \eqref{eq:reduced-cobar-differential}
square to zero: the two orders of merging, or splitting, two places have
opposite signs. Postcomposition and precomposition commute, so the sign in
\eqref{eq:bar-cobar-total} gives $D^2=0$. The omitted cobar summand is isolated:
its differential is zero and there is no incoming differential.

\smallskip\noindent\emph{2. The bar homology, directly from resolutions.}
Suppose first that $V$ is finite-dimensional. The augmented free bar resolution
has terms $P_p=A\otimes\bar A^{\otimes p}$ and differential
\[
 \begin{split}
 \partial_P(a_0[a_1|\cdots|a_p])
 &=a_0a_1[a_2|\cdots|a_p]\\
 &\quad+\sum_{j=1}^{p-1}(-1)^j
       a_0[a_1|\cdots|a_ja_{j+1}|\cdots|a_p],
 \end{split}
\]
with augmentation $P_0=A\xrightarrow{\varepsilon}\C$.
Put $\bar a=a-\varepsilon(a)1$. A contracting homotopy of this augmented
complex, as a complex of vector spaces, is
\[
 s_P(a_0[a_1|\cdots|a_p])=1[\bar a_0|a_1|\cdots|a_p],
 \qquad s_P(c)=c1\quad(c\in\C).
\]
Indeed, consecutive interior terms of $\partial_Ps_P+s_P\partial_P$ cancel.
The remaining terms are $\bar a_0[a_1|\cdots|a_p]$ and
$\varepsilon(a_0)1[a_1|\cdots|a_p]$, whose sum is the original tensor.
This also checks degree zero with the augmentation included.

The Koszul complex has terms $K_p=A\otimes\wedge^pV$ and differential
\[
 \partial_K(a\otimes v_1\wedge\cdots\wedge v_p)
 =\sum_{j=1}^p(-1)^{j-1}av_j\otimes
           v_1\wedge\cdots\wedge\widehat v_j\wedge\cdots\wedge v_p.
\]
It too resolves the augmentation module. Here is an explicit verification.
Choose a basis $x_1,\ldots,x_d$ of $V$. On $S^mV\otimes\wedge^pV$ with
$m+p>0$, set
\begin{equation}\label{eq:koszul-homotopy}
 s_K(a\otimes\omega)=\frac1{m+p}
       \sum_{i=1}^d\frac{\partial a}{\partial x_i}\otimes(x_i\wedge\omega).
\end{equation}
Set $s_K=0$ on constants, and include $\C\to K_0$ as the homotopy in
augmentation degree. If $\iota_i$ is contraction on $\wedge^\bullet V$ by the dual
basis vector, then
\[
 \partial_K=\sum_i x_i\iota_i,\qquad
 \left\{\partial_K,\sum_i\partial_{x_i}(x_i\wedge- )\right\}
    =\sum_i x_i\partial_{x_i}+\sum_i(x_i\wedge- )\iota_i.
\]
The right-hand side acts by $m+p$. This proves
$\partial_Ks_K+s_K\partial_K=\id$ in positive total degree.
The derivative in \eqref{eq:koszul-homotopy} is the natural map
$S^mV\to S^{m-1}V\otimes V$, so this formula does not depend on the basis.

There is an $A$-linear comparison map $j:K\to P$,
\begin{equation}\label{eq:bar-koszul-comparison}
 j_p(a\otimes v_1\wedge\cdots\wedge v_p)
   =\sum_{\sigma\in S_p}\operatorname{sgn}(\sigma)
           a[v_{\sigma(1)}|\cdots|v_{\sigma(p)}].
\end{equation}
Its interior bar terms cancel in pairs by swapping the two factors that are
multiplied. The first bar terms, grouped by the first factor, are exactly
$j_{p-1}\partial_K$. Thus $j$ is a chain map lifting the identity of $\C$.

For completeness, such a comparison of free resolutions is a homotopy
equivalence for an elementary reason. Construct a reverse map degree by degree
on the free generators. The image of the differential of a generator is a
cycle in the target; the target contraction just constructed supplies a lift
of that cycle. Extend the lift $A$-linearly. This gives a chain map lifting
the identity. If $r$ is either composite minus the identity, construct an
$A$-linear homotopy $H$ recursively: on a free generator $e$ in degree $p$,
\[
 H_p(e)=s\bigl(r_p(e)-H_{p-1}\partial(e)\bigr).
\]
The argument of $s$ is a cycle, by the identity already proved in degree
$p-1$; hence $\partial H+H\partial=r$. In degree zero it has zero
augmentation. Here $s$ is $s_P$ or $s_K$, and the formula is extended
$A$-linearly from the generators. This proves the asserted homotopy
equivalence without invoking a cohomology formula.

Tensoring over $A$ with the augmentation module identifies $P$ with $BA$ and
$K$ with $(\wedge^\bullet V,0)$. The resulting homotopy equivalence gives
\begin{equation}\label{eq:bar-homology}
 H_p(BA)=\wedge^pV,
\end{equation}
represented by the unnormalized antisymmetrization in
\eqref{eq:bar-koszul-comparison}. Its internal symmetric degree is $p$.
The maps preserve internal degrees and the multidegree assigned to the basis
vectors. For arbitrary algebraic $V$, every chain lies in the bar complex of
a finite-dimensional subspace, so the same conclusion follows by taking the
filtered union.

\smallskip\noindent\emph{3. Natural finite contractions and the cobar complex.}
We now choose homotopies that are natural in $V$ and preserve every grading.
This is stronger than the existence of arbitrary vector-space splittings.
For $n>0$, let $\mathcal P_{n,p}$ be the complex vector space with basis the
ordered partitions
\[
 [B_1|\cdots|B_p],\qquad
 B_1\sqcup\cdots\sqcup B_p=\{1,\ldots,n\},\quad B_i\ne\varnothing.
\]
It is zero outside $1\le p\le n$. Its differential $b$ merges adjacent
blocks with the signs in \eqref{eq:reduced-bar-differential}. The symmetric
group $S_n$ acts by relabeling. This is the multilinear component of the bar
complex for $S(\C^n)$. By \eqref{eq:bar-homology}, its homology is the sign
representation in degree $n$, spanned by
\[
 z_n=\sum_{\sigma\in S_n}\operatorname{sgn}(\sigma)
                 [\{\sigma(1)\}|\cdots|\{\sigma(n)\}].
\]
There is no homology in other degrees.

Give the ordered-partition basis the standard inner product, and write
$b^{\mathsf t}$ for the transpose matrix. This auxiliary inner product is
on the finite rational complex, not on $V$. Let $\Pi_n$ be zero outside
degree $n$ and, in degree $n$, let
\[
 \Pi_n=\frac1{n!}z_nz_n^{\mathsf t}.
\]
The Laplacian $L_n=bb^{\mathsf t}+b^{\mathsf t}b$ has kernel
$\ker b\cap\ker b^{\mathsf t}$, which maps isomorphically to homology.
Indeed, an orthogonal decomposition of $\ker b$ into $\im b$ and its
orthogonal complement gives this identification. Thus its kernel is exactly
the image of $\Pi_n$. Define the rational matrices
\begin{equation}\label{eq:finite-green}
 G_n=(L_n+\Pi_n)^{-1}(\id-\Pi_n),\qquad
 h_{\mathrm{bar}}=b^{\mathsf t}G_n,\qquad h_\Omega=bG_n.
\end{equation}
The inverse exists: $L_n$ is positive definite on the orthogonal complement
of its kernel, and $\Pi_n$ is the identity on the kernel. All its entries
are rational, and all these matrices commute with $S_n$.

Since $b$ and $b^{\mathsf t}$ commute with $L_n$ and annihilate $\Pi_n$,
they commute with $G_n$. Consequently
\[
 bh_{\mathrm{bar}}+h_{\mathrm{bar}}b=\id-\Pi_n,
 \qquad h_{\mathrm{bar}}^2=0,
 \qquad h_{\mathrm{bar}}\Pi_n=\Pi_nh_{\mathrm{bar}}=0.
\]
For the cochain differential $b^{\mathsf t}$ the analogous identities hold
with $h_\Omega=bG_n$. These are explicit finite-matrix formulas for all the
homotopies; no equivariant choice of a complement remains unspecified.

To pass to $V$, use the natural identification
\begin{equation}\label{eq:partition-schur}
 \mathcal P_{n,p}\otimes_{\C[S_n]}V^{\otimes n}
 \ \cong\!
 \bigoplus_{\substack{n_1+\cdots+n_p=n\\n_i>0}}
             S^{n_1}V\otimes\cdots\otimes S^{n_p}V.
\end{equation}
Here the right group action is obtained by inverting the relabeling action. A partition tensored
with $v_1\otimes\cdots\otimes v_n$ maps to
$\prod_{i\in B_1}v_i\otimes\cdots\otimes\prod_{i\in B_p}v_i$.
The stabilizer of a partition permutes entries within its blocks, so this
map is an isomorphism on each orbit. Under it, $b$ becomes the reduced bar
differential.

Under the same identification, $b^{\mathsf t}$ becomes the reduced cobar
differential. In fact, transposing a merger splits a block into all ordered
pairs of nonempty subsets, with sign $(-1)^j$ in slot $j$. This is exactly
the reduced primitive coproduct of the corresponding monomial. When some
$v_i$ coincide, the repeated subsets give the required binomial coefficients.
Thus the second contraction in \eqref{eq:finite-green} proves directly that
\begin{equation}\label{eq:cobar-homology}
 H^q(\Omega A)=\wedge^qV.
\end{equation}
For $n=0$ the homotopy is zero: retain the isolated degree-zero bar summand
and omit the isolated degree-zero cobar summand as above.

Here are the inclusions and projections, with their normalizations. On bar
homology take
\[
 \begin{split}
 i_{\mathrm{bar}}(v_1\wedge\cdots\wedge v_p)
   &=\sum_{\sigma\in S_p}\operatorname{sgn}(\sigma)
                       [v_{\sigma(1)}|\cdots|v_{\sigma(p)}],\\
 p_{\mathrm{bar}}&=\frac1{p!}q_p\pi_1^{\otimes p}.
 \end{split}
\]
In degree zero both are the identity of $\C$. On cobar cohomology take
\[
 i_\Omega=a_q,\qquad p_\Omega=q_q\pi_1^{\otimes q}\quad(q\ge1).
\]
The projections vanish unless total symmetric degree equals homological or
cohomological degree. Both composites $ip$ are the projections induced by
$\Pi_n$, and $pi=\id$. In particular, all the side conditions hold with
these specified normalizations.

As a low-degree check, for $u,v\in V$ the formulas give
\[
 \begin{aligned}
 h_{\mathrm{bar}}[uv]&=-\tfrac12([u|v]+[v|u]),&
 d_{\mathrm{bar}}[u|v]&=-[uv],\\
 h_\Omega[u|v]&=-\tfrac12[uv],&
 d_\Omega[uv]&=-[u|v]-[v|u].
 \end{aligned}
\]
Thus on $V\otimes V$, $dh+hd$ is the symmetric projection, complementary
to $a_2q_2$. In particular, $d_\Omega[v^2]=-2[v|v]$; the multiplicity must
not be discarded.

\smallskip\noindent\emph{4. The contraction on cochains and its signs.}
Put $P_{\mathrm{bar}}=i_{\mathrm{bar}}p_{\mathrm{bar}}$ and
$P_\Omega=i_\Omega p_\Omega$. For $f:(BA)_p\to(\Omega A)^q$ define
\begin{equation}\label{eq:hom-contraction}
 \begin{aligned}
 \widetilde p(f)&=p_\Omega f i_{\mathrm{bar}},&
 \widetilde i(c)&=i_\Omega c p_{\mathrm{bar}},\\
 \widetilde h(f)&=h_\Omega f+(-1)^qP_\Omega f h_{\mathrm{bar}}.
 \end{aligned}
\end{equation}
The first summand of $\widetilde h$ satisfies
\[
 D(h_\Omega f)+h_\Omega(Df)=(\id-P_\Omega)f;
\]
the terms involving $f\,d_{\mathrm{bar}}$ cancel because its two output
degrees differ by one. For $s(f)=(-1)^qP_\Omega f h_{\mathrm{bar}}$, the
identities $d_\Omega P_\Omega=P_\Omega d_\Omega=0$ give
\[
 Ds(f)+s(Df)
   =P_\Omega f(h_{\mathrm{bar}}d_{\mathrm{bar}}
                          +d_{\mathrm{bar}}h_{\mathrm{bar}})
   =P_\Omega f(\id-P_{\mathrm{bar}}).
\]
Adding gives
\[
 D\widetilde h+\widetilde hD
  =\id-\widetilde i\widetilde p,\qquad
 \widetilde p\widetilde i=\id.
\]
The side conditions on the two contractions give
$\widetilde h^2=\widetilde h\widetilde i=
\widetilde p\widetilde h=0$; in the square, the two mixed terms vanish
because $h_\Omega P_\Omega=P_\Omega h_\Omega=0$.
The target is \eqref{eq:hk-r}, with zero differential and the indicated
shift $p+q=n+2$.

Now set
\[
 p_H=\widetilde p\mathsf T,\qquad
 i=\mathsf T^{-1}\widetilde i,\qquad
 h=\mathsf T^{-1}\widetilde h\mathsf T.
\]
These give \eqref{eq:sdr}. Fixed scalar changes of coordinates on the
cohomology summands conjugate $i,p_H$ and leave $ip_H,h$ unchanged. We use
the conventions in \eqref{eq:classical-normalization}, in particular the
minus sign on the curvature summand. With them the representatives of
$\mu,\delta,\varphi$ have primitive parts
\[
 m_1(v,w)=\tfrac12\mu(v,w),\qquad
 \Delta_1(v)=a_2\delta(v),\qquad \Phi_1=-a_3\varphi.
\]
Convolution with $\eta$ extends the first two by the biderivation and
$\Delta_0$-derivation rules, respectively. This verifies the representatives
used in the quadratic calculation below. The construction also includes
$H^{-1}(\mathcal B)=V$ and the bivector summand of $H^0$; neither is removed
by normalization.

\smallskip\noindent\emph{5. Completion, continuity, and universal ideals.}
The matrices in \eqref{eq:finite-green} act only on the finite
ordered-partition spaces. After \eqref{eq:partition-schur}, they are finite
Schur operations on $V$. They preserve internal symmetric degree and every
weight grading of $V$. Their extensions to completed tensor powers of
linearly compact spaces are therefore continuous; no inner product or
basis of such a space is used.

The bar and cobar homotopies preserve the total weight and symmetric degree
on their respective sides. In \eqref{eq:translation-explicit}, the part of
an input removed by its coproduct is multiplied back into the output.
Consequently both $\mathsf T$ and its inverse preserve the differences of
these two degrees, as does the cochain homotopy. This proves preservation
of \eqref{eq:degree-difference}.

For continuity of convolution in the completed setting, fix output weight
at most $N$. A nonnegative-order cochain receives only input weights at
most $N$ in such a component. There are finitely many symmetric degrees
and weight distributions in this range, and each Schur operation and
coproduct component is a finite continuous operation. All the formulas
above are therefore finite sums on each bounded-weight test. They are
compatible as $N$ increases. The quotient pieces keep their original
linearly compact topologies; no finite-dimensional quotient is required
to be preserved by the cochain. This proves the completed contraction,
and the rank bound of Section~\ref{sec:compatible-filtration} applies to
its subsequent positive-order recursions.

Finally, the operations just constructed use only permutations, symmetric
and exterior projectors, homogeneous projections, the symmetric-bialgebra
maps, and rational coefficients from finite matrices. They introduce no
$\mu,\delta,\varphi$ vertices. Applied to a diagram containing an insertion
of a classical relation, they give linear combinations of diagrams still
containing that insertion. Hence they preserve vertex degree and the
relation prop ideal. The bounded-weight continuity just proved gives the
same assertion for its completion. This proves all parts of the lemma.
\end{proof}

The finite-dimensional, untruncated Gerstenhaber--Schack cohomology calculation
also appears in \cite[Proposition~3.11]{Sh}. The argument above proves the
specific normalized and completed version used here, independently of that
reference. In particular, it supplies the homotopies and their filtration
properties, not only a cohomology isomorphism.

From now on, $\mathcal B$ and $\mathcal L$ denote the continuous completed
versions of these complexes. We use the retract on their positive-order
subcomplexes; a subscript $>0$ denotes that part. Their cohomology coordinates
are continuous maps between completed exterior powers. In degree zero they
are $(\End_{\mathrm{cont}}(V)\oplus\ext{2}V)_{>0}$.

\subsection{The quadratic obstruction equations}
\label{sec:quadratic-relations}

For a triple $\gamma=(\mu,\delta,\varphi)$, do not yet impose any identities. Extend $\mu$ as a skew
biderivation of the exterior algebra, and extend $\delta$ as an exterior derivation. Let $\mathcal
R(\gamma)$ be the following four homogeneous quadratic expressions:
\begin{equation}\label{eq:classical-rel}
 \begin{split}
 R_{3,1}(x,y,z)&=[[x,y],z]+[[y,z],x]+[[z,x],y],\\
 R_{2,2}(x,y)&=\delta([x,y])-[x,\delta(y)]+[y,\delta(x)],\\
 R_{1,3}(x)&=d_\delta^2(x)-[\varphi,x],\\
 R_{0,4}&=d_\delta\varphi.
 \end{split}
\end{equation}
The subscripts record input/output arities. These four expressions generate the classical relation
prop ideal $J$. Thus $\mathcal R(\gamma)=0$ is precisely the Lie quasibialgebra condition,
equivalently the big-bracket Maurer--Cartan equation in the conventions above.

Write $x$ for a perturbation of $(m_0,\Delta_0,1)$. Use polynomial quantum identity defects:
associativity, multiplicativity of the coproduct, quasi-coassociativity written as
\[
 ((\id\otimes\Delta)\Delta)\Phi-
          \Phi((\Delta\otimes\id)\Delta),
\]
and the pentagon. Products have fixed parentheses before associativity is imposed. Choose the multiplicativity defect to be
$(m\otimes m)(\id\otimes\tau\otimes\id)(\Delta\otimes\Delta)-\Delta m$.
With the corresponding signs the linearization is
\begin{equation}\label{eq:quantum-defects}
 \mathcal E(x)=dx+N(x),\qquad N(x)=O(x^2)\in\mathcal B^2.
\end{equation}

The quadratic projection of these defects is \eqref{eq:classical-rel}. For precision, use the normalized first-order representatives
\[
 m_1(a,b)=\tfrac12\{a,b\}_\mu,\qquad
 \Delta_1(v)=a_2\delta(v),\qquad
 \Phi_1=-a_3\varphi,
\]
where $\{\ ,\ \}_\mu$ is the biderivation of $S(V)$ extending $\mu$, and $\Delta_1$ is extended as a
$\Delta_0$-derivation. These representatives are obtained from the bar/cobar retract above.
For a normalized cochain $c$ of input/output arity $(p,q)$, write
\[
 P_{p,q}(c)=q_q\pi_1^{\otimes q}\,c\circ(p!a_p),
 \qquad a_0=\id_{\C},
\]
where $a_p$ is followed by the primitive inclusions into $A^{\otimes p}$.
Thus $P_{p,q}$ uses unnormalized antisymmetrization on the primitive inputs and
quotient exterior projection on the primitive outputs. Let
$\mathcal E^{(2)}_{p,q}(\gamma)$ be the quadratic term of the corresponding
quantum defect evaluated on these first-order representatives. The four raw
projections, before changing the signs of the cohomology coordinates, are
\begin{equation}\label{eq:raw-quadratic-projections}
 \begin{aligned}
 P_{3,1}\bigl(\mathcal E^{(2)}_{3,1}(\gamma)\bigr)&= R_{3,1}(\gamma),&
 P_{2,2}\bigl(\mathcal E^{(2)}_{2,2}(\gamma)\bigr)&=-R_{2,2}(\gamma),\\
 P_{1,3}\bigl(\mathcal E^{(2)}_{1,3}(\gamma)\bigr)&=-R_{1,3}(\gamma),&
 P_{0,4}\bigl(\mathcal E^{(2)}_{0,4}(\gamma)\bigr)&= R_{0,4}(\gamma).
 \end{aligned}
\end{equation}
Accordingly, in degree two we use signs $+,-,-,+$ on the exterior projections
of arities $(3,1),(2,2),(1,3),(0,4)$, respectively.

For example, on a primitive input $v$, the primitive alternating part of the
quasi-coassociativity defect is
\[
 -d_\delta^2(v)+[\varphi,v].
\]
Indeed, $q_3((\id\otimes\Delta_1)\Delta_1-
(\Delta_1\otimes\id)\Delta_1)(v)=-d_\delta^2(v)$, while the commutator with $-a_3\varphi$
contributes $[\varphi,v]$. This checks both the relative coefficient and the sign of the curvature
term. The other components follow by the same primitive-input computation. This is the normalized
version of the semiclassical computation in \cite[Proposition 2.1]{EH}.

Consequently, with these fixed identifications of the cohomology summands,
\begin{equation}\label{eq:quadratic-projection}
 p_H\mathcal E(i(\gamma))=\mathcal R(\gamma)+O(\gamma^3).
\end{equation}
The next lemma upgrades this quadratic identification to a comparison of completed relation ideals once ideal membership is established.

\begin{lemma}[Comparison of quadratic relation ideals]\label{lem:relation-ideal}
Let $R=(R_j)$ be homogeneous quadratic equations in formal variables $\gamma$, and let $J$ be their completed ideal. Suppose
\[
 \vartheta(\gamma)=\gamma+O(\gamma^2),\qquad
 K(\vartheta(\gamma))\in J,\qquad
 K(\vartheta(\gamma))=R(\gamma)+O(\gamma^3).
\]
Assume that all expressions are locally finite in the completion in use. Then
\begin{equation}\label{eq:ideal-comparison}
 K(\vartheta(\gamma))=(\id+M_+(\gamma))R(\gamma),
\end{equation}
where $M_+$ has positive order. The two vectors of equations generate the same completed ideal after the coordinate change $\vartheta$.

The same statement holds for a homogeneous prop ideal. In that case the entries of $M_+$ are
operators that compose and tensor a relation component with other operations, rather than scalar
coefficients.
\end{lemma}

\begin{proof}
Subtract $R$. Its homogeneous component of degree $r\geq3$ lies in the degree-$r$ part of $J$. Since
$J$ is generated in degree two, this component is a sum of expressions containing one distinguished
relation and $r-2$ additional variable occurrences. Choose such an expression in each degree. They
assemble into $M_+$, and
\[
 (\id+M_+)^{-1}=\sum_{k\geq0}(-M_+)^k
\]
converges. The same proof in a prop uses diagrams with one distinguished relation vertex. It
requires neither a regular sequence of relations nor an identification of ideals with their
radicals.
\end{proof}

\subsection{Normalization of comparison twists}
\label{sec:twist-normalization}

Reflection of equivalences requires the quantum comparison to induce the identity on the bivector
part of degree-zero cohomology. We verify that normalization here. Let $f\in\ext{2}V$, assigned
vertex degree one together with $\mu,\delta,\varphi$. The universal equivalence between $Q(\gamma)$
and $Q(\gamma^f)$ supplied by \cite[Proposition 5.1]{EH} can be normalized to be the identity at
$f=0$: compose it with the inverse of its specialization there. Its comparison twist and change of
variables then have first terms
\begin{equation}\label{eq:twist-leading}
 T_Q(\gamma,f)=1+a_2(f)+O((\gamma,f)^2),\qquad
 A_Q(\gamma,f)=\id+O((\gamma,f)^2).
\end{equation}
Here the first formula fixes the twist direction as in \eqref{eq:quantum-twist}.

To verify the coefficient, at vertex degree one the only possible normalized twist depending on $f$
is $c\,a_2(f)$. A change of variables depending only linearly on $f$ vanishes: it would multiply an
alternating pair into a symmetric output. Compare the terms involving one $\mu$ and one $f$ in the
coproduct identity. Their primitive alternating part is
\[
 \delta^f(x)-\delta(x)=c[f,x].
\]
A degree-two change of variables contributes a cohomological boundary and disappears under this
projection. The classical twist formula requires $[f,x]$ with coefficient one. This operation is
nonzero universally, and there is no relation involving just one $\mu$ and one free $f$ that could
change its coefficient. Hence $c=1$. Comparing the terms with one $\delta$ and one $f$ in the
associator identity gives, with \eqref{eq:classical-normalization}, the term $d_\delta f$ in
\eqref{eq:twist}. Thus \eqref{eq:twist-leading} induces the identity on the bivector part of
degree-zero cohomology.

\subsection{Comparison of equations and equivalences}\label{sec:normal-form-proof}

In the proof, $\mathcal E$ denotes the full quantum identity defects, and $\mathcal R$ the four
classical relations. The contraction defines a slice with cohomology coordinate $z$ and a uniquely
determined complementary coordinate $y(z)$. The function $\mathcal K(z)$ is the cohomology part of
the defects on this slice. Finally, $\vartheta$ is the coordinate change obtained by putting a
universal quantization into the slice. The decisive step is to compare $\mathcal K\circ\vartheta$
with $\mathcal R$ as systems of equations.

\begin{proof}[Proof of Theorem~\ref{thm:normal-form}]
All references to a first or unmatched filtration layer are made in a fixed bounded-weight range,
as in Section~\ref{sec:compatible-filtration}.

\smallskip\noindent\emph{1. A slice.}
The contraction gives a continuous splitting
\[
 \mathcal B^n=B^n\oplus H^n\oplus E^n,
 \qquad B^n=\im d,\quad H^n=i(\mathcal L^n),\quad E^n=\im h,
\]
where $d:E^n\to B^{n+1}$ is an isomorphism with inverse $h$. Write $p_{\mathrm{bdry}}=dh$ for the
boundary projection. A normalized change of variables and twist has leading action $da$ for
$a\in\mathcal B^0$. At each order its $E^0$-component therefore removes the $B^1$-component of the
perturbation. Iterating puts every quantum structure into the slice
\[
 x=i(z)+y,\qquad z\in\mathcal L^1,\quad y\in E^1.
\]

For a point of this slice, the equations $p_{\mathrm{bdry}}\mathcal E(x)=0$ are equivalent to
\begin{equation}\label{eq:implicit-y}
 y=-hN(i(z)+y).
\end{equation}
They have a unique positive-order solution $y=y(z)=O(z^2)$, determined recursively. Define
\begin{equation}\label{eq:kuranishi}
 \mathcal K(z)=p_H\mathcal E(i(z)+y(z))
             =\mathcal R(z)+O(z^3).
\end{equation}
The slice equation kills the boundary component of the quantum defects, and $\mathcal K(z)$ is their
cohomology component. It remains to prove that $\mathcal K(z)=0$ forces the $E^2$-component to
vanish. We do this by comparison with the universal classical relation ideal.

\smallskip\noindent\emph{2. Comparing the full equations.}
Lift the universal quantization formulas to the completed free prop on $\mu,\delta,\varphi$, before
imposing their relations. Let $J$ be the completed homogeneous ideal generated by
\eqref{eq:classical-rel}. Every quantum identity defect of the lift lies in $J$, because the
quantization is defined on the quotient prop.

Apply the slice-normalization recursion to these lifted formulas. Off the associative locus, fix
parentheses and formal inverses in the gauge formulas; modulo $J$ they are the usual gauge
operations. These extensions have the same linearized action, which is all that the recursion needs.
Lemma~\ref{lem:contraction} shows that each normalization operation preserves $J$ and vertex degree.
Hence the normalized lift still satisfies all the quantum identities modulo $J$.

Its surviving coordinate has the form
\begin{equation}\label{eq:theta}
 z=\vartheta(\gamma)=\gamma+O(\gamma^2).
\end{equation}
The identity linear term is exactly \eqref{eq:classical-normalization}. Thus $\vartheta$ has a
formal inverse. Modulo $J$, the $E^1$-component of the normalized lift solves \eqref{eq:implicit-y}.
Uniqueness of that recursion identifies it with $y(\vartheta(\gamma))$ modulo $J$. Therefore
\[
 \mathcal E\bigl(i(\vartheta(\gamma))+y(\vartheta(\gamma))\bigr)\in J,
 \qquad
 \mathcal K(\vartheta(\gamma))\in J.
\]
Its quadratic part is $\mathcal R(\gamma)$ by \eqref{eq:quadratic-projection}. Lemma~\ref{lem:relation-ideal} now gives
\begin{equation}\label{eq:relation-matrix}
 \mathcal K(\vartheta(\gamma))
       =(\id+M_+(\gamma))\mathcal R(\gamma),
\end{equation}
with $M_+$ positive. Hence $\id+M_+$ is invertible, and \eqref{eq:relation-matrix} identifies the
completed relation ideals after the change of coordinates $\vartheta$. This is an identity of
ideals, not only of their quadratic terms. In particular,
\[
 \mathcal K(\vartheta(\gamma))=0
       \quad\Longleftrightarrow\quad \mathcal R(\gamma)=0.
\]
Suppose now that $\mathcal K(z)=0$. Put $\gamma=\vartheta^{-1}(z)$. Then $\mathcal R(\gamma)=0$, so
$Q(\gamma)$ is an actual quasibialgebra. Its normalized representative has cohomology coordinate
$z$, and its other slice coordinate must be $y(z)$ by \eqref{eq:implicit-y}. Thus \emph{all}
identity defects of $i(z)+y(z)$ vanish. This proves sufficiency of the slice equations and
assertion~\textup{(i)}.

\smallskip\noindent\emph{3. Comparing equivalences.}
The relevant degree-zero cohomology is
\[
 H^0(\mathcal B_{>0})
   =\bigl(\End_{\mathrm{cont}}(V)\oplus\ext{2}V\bigr)_{>0}.
\]
Functoriality quantizes a linear change of variables. Twist compatibility, with
\eqref{eq:twist-leading}, quantizes a bivector twist. After normalizing the endpoints, these
comparisons induce the identity on the displayed cohomology. The normalization of the endpoints does
not alter this leading class: their change due to the equivalence contains both its parameter and a
positive structure perturbation, and is of higher order.

Let $x_\gamma$ and $x_{\gamma'}$ be the normalized quantizations, and suppose a positive quantum
equivalence connects them. At its first unmatched filtration layer, let $a\in\mathcal B^0$ be the
parameter. Its leading effect on the structure is $da$; products of $a$ with a structure
perturbation have higher order. Both endpoints have zero $B^1$-component. Projecting their
difference to $B^1$ therefore gives
\[
 da=0.
\]
First remove the $\End_{\mathrm{cont}}(V)$ component of the class of $a$ by a positive linear
change of variables and its functorial quantization. Next remove the $\ext{2}V$ component by a
classical twist and the quantum comparison \eqref{eq:twist-leading}. Composing the inverses of these
comparisons with
the given equivalence changes the source only within its classical equivalence class. The residual
leading cocycle is a boundary.

These boundaries are realized by actual inner coboundary equivalences, not merely by infinitesimal
corrections. For a unit $u$ normalized by $\varepsilon(u)=1$, put
\[
 T_u=(u\otimes u)\Delta(u^{-1}),\qquad
 \operatorname{Ad}_u(b)=ubu^{-1}.
\]
Direct substitution in \eqref{eq:quantum-twist} gives
\begin{equation}\label{eq:inner-equivalence}
 \begin{split}
 \Delta^{T_u}(\operatorname{Ad}_u b)
    &=(\operatorname{Ad}_u\otimes\operatorname{Ad}_u)\Delta(b),\\
 \Phi^{T_u}&=(\operatorname{Ad}_u)^{\otimes3}\Phi.
 \end{split}
\end{equation}
Thus twisting by $T_u$ and transporting back by $\operatorname{Ad}_u$ is a self-equivalence. If
$u=1+v+\cdots$, its leading parameter is the boundary of $v\in\mathcal B^{-1}=\bar A$. This removes
the remaining boundary class without changing either normalized structure.

The unmatched order has now increased. Repeat. The positive corrections stabilize in bounded total
weight by the rank bound in Section~\ref{sec:compatible-filtration}. Their composition therefore
converges to a classical change of variables and one classical twist; successive twists combine by
\eqref{eq:twist}, with the intervening linear changes acting on their parameters. The remaining
quantum equivalence tends to the identity. Hence the limiting normalized structures agree, and the
invertibility of $\vartheta$ implies that the limiting classical source is $\gamma'$. This proves
the forward implication in assertion~\textup{(ii)}. The reverse implication is functoriality and
twist compatibility.

\smallskip\noindent\emph{4. Passage to the completion.}
Every operation used above preserves degree differences. Every nonconstant term of a recursion
contains additional positive perturbation vertices. By Section~\ref{sec:compatible-filtration}, the
recursions for gauges, $y$, $\vartheta^{-1}$, and $(\id+M_+)^{-1}$ stabilize in bounded total
weight. Lemma~\ref{lem:contraction} proves continuity inside each such range. This justifies every
formal manipulation after evaluation on the completed spaces and completes the proof.
\end{proof}

\section{Convergence and proof of the classification}\label{sec:convergence}

We first evaluate the universal quantization on arbitrary pronilpotent classical data. We then apply
Theorem~\ref{thm:normal-form} to the reconstruction in Section~\ref{sec:reconstruction}. Equality of
the closed weight and augmentation filtrations connects these two constructions in the uniqueness
argument.

\subsection{Convergence of universal formulas}

Let $(\g,\delta,\varphi)$ be as in Theorem~\ref{thm:classification}. Write $\Gamma^1\g=\g$ and
\[
 \Gamma^{r+1}\g=\overline{[\g,\Gamma^r\g]}.
\]
The $1$-cocycle identity for $\delta$ implies, by induction, that
\begin{equation}\label{eq:delta-filtration}
 \delta(\Gamma^r\g)\subset
 \sum_{i+j\ge r+1}\Gamma^i\g\hc \Gamma^j\g.
\end{equation}
Sums are understood as closed subspaces. The induction uses
$[\Gamma^i\g,\Gamma^j\g]\subset \Gamma^{i+j}\g$; continuity deals with closures.

For an explicit convergence estimate, set $\g_a=\Gamma^{a+1}\g$, $a\ge0$. A bracket raises the sum
of these shifted indices by one, a cobracket does not decrease it, and an occurrence of $\varphi$
creates three outputs of nonnegative index.

Fix a component of a universal formula between tensor products of symmetric powers. Let $p$ and
$q$ be the total numbers of primitive input and output strands in its underlying Lie quasibialgebra
diagram. These are the total symmetric degrees, not the numbers of algebra inputs and outputs.
If the diagram contains $a$ brackets, $b$ cobrackets, and $c$ curvature vertices, then
\begin{equation}\label{eq:strand-count}
 q-p=-a+b+3c.
\end{equation}
Project every output to a finite-dimensional nilpotent Lie quotient of class $s$. A nonzero output
must have total shifted index at most $q(s-1)$, so
\begin{equation}\label{eq:vertex-bound}
 a\le q(s-1),\qquad
 b+3c=a+q-p,\qquad
 a+b+c\le 2q(s-1)+q-p.
\end{equation}
Thus only finitely many diagrams contribute to fixed input/output symmetric degrees in a fixed
finite-dimensional Lie quotient. Also $p\le a+q\le qs$, so only finitely many input symmetric
degrees can contribute to a fixed output degree.

The same estimate works for twist formulas: if there are $d$ bivector vertices, add $2d$ to the
right-hand side of \eqref{eq:strand-count}. This bounds $d$ as well. No conilpotence of $\delta$ is
used.

It follows that the universal quantization, its universal normalizing coordinate changes, and the
universal comparison twists define continuous operations on
\[
 B_Q\cong\prod_{n\ge0}\wh{S^n\g}
\]
with its completed PBW topology. This is the topology obtained by testing finite-dimensional Lie
quotients and bounded symmetric degrees; the displayed identification is a vector-space
identification, not an assertion that the quantized multiplication is the ordinary multiplication of
$U(\g)$.

\begin{remark}
There is no specialization map $\C[[\hbar]]\to\C$ with $\hbar\mapsto1$. Indeed, $\hbar-1$ is a unit
in $\C[[\hbar]]$. Evaluation is justified here only after the coefficientwise local-finiteness
argument above. This is the appropriate interpretation of ``setting $\hbar=1$.''
\end{remark}

\subsection{Locality and rigidity}

The augmentation of $B_Q$ is the standard projection to its degree-zero component. Its kernel is
topologically nilpotent. Indeed, an $N$-fold product of augmentation elements has at least $N$
primitive input strands. In a bounded output degree $q$ and a quotient of class $s$,
\eqref{eq:vertex-bound} makes it zero for $N>qs$. Hence every finite-dimensional continuous quotient
algebra is local.

There are enough such quotient algebras: the continuous dual of the linearly compact associative
algebra $B_Q$ is a coalgebra, and its finite-dimensional subcoalgebras dualize to a cofinal family
of finite-dimensional quotient algebras. Thus $B_Q$ is an inverse limit of local algebras.

The following argument establishes rigidity directly from locality.

\begin{lemma}\label{lem:local-rigidity}
The finite-dimensional continuous representations of a complete local quasibialgebra form a rigid category.
\end{lemma}
\begin{proof}
Let $M$ be such a representation. The functor $N\mapsto N\otimes M$ is represented by the topological bimodule
\[
 P=B\otimes M,\qquad
 b\cdot(c\otimes m)=\Delta(b)(c\otimes m),\qquad
 (c\otimes m)\cdot b=cb\otimes m.
\]
In other words, $P\otimes_BN\cong N\otimes M$. Filter $M$ with trivial one-dimensional successive
quotients. The resulting filtration of the left $B$-module $P$ has successive quotients the regular
module $B$. These extensions split continuously as left modules: a lift of $1$ in a quotient $B$
defines a splitting by multiplication. Hence $P$ is a finite-rank free left $B$-module.

The right adjoint
\[
 R_M(N)=\Hom_{B,\mathrm{cont}}(P,N)
\]
is exact and finite-dimensional on finite-dimensional $N$. To check continuity
of its induced $B$-action, choose a continuous left $B$-basis $e_1,\ldots,e_r$
of $P$ and write
\[
 e_i b=\sum_{j=1}^r r_{ij}(b)e_j.
\]
The coefficient maps $r_{ij}:B\to B$ are continuous: they are the coordinate
maps of the continuous right action in this left basis. Under
$R_M(N)\cong N^{\oplus r}$, the action is
\[
 (b\cdot f)(e_i)=f(e_i b)=\sum_{j=1}^r r_{ij}(b)\,f(e_j).
\]
Its matrix entries are the continuous maps $B\xrightarrow{r_{ij}}B\to\End(N)$,
so $R_M(N)$ is a continuous $B$-module.
The associativity constraint and the adjunction counit give a natural map
\[
 N\otimes R_M(\one)\longrightarrow R_M(N).
\]
It is an isomorphism for $N=\one$. Both sides are exact in $N$, so a composition-series induction
makes it an isomorphism for every $N$. Thus the adjunction exhibits $R_M(\one)$ as a dual of $M$.
Apply the same argument to $M\otimes N$ to obtain the other dual.
\end{proof}

Thus $\Rep^{\mathrm{cont}}_{\mathrm{fd}}B_Q$ is rigid and unipotent. By Lemma~\ref{lem:duals}, its
forgetful quasi-fiber functor supplies a continuous quasi-antipode. Hence $B_Q$ is quasi-Hopf and
its continuous dual $H_Q=B_Q^\vee$ is a coconnected coquasi-Hopf algebra. The latter has a
coassociative coproduct and a quasi-associative multiplication, whereas $B_Q$ has associative
multiplication and a quasi-coassociative coproduct.

\subsection{The intrinsic augmentation filtration}\label{sec:intrinsic}
Give $\g$ its closed lower-central filtration, with $\g$ in weight one, and give $B_Q$ the total
weight on PBW monomials. Denote this filtration by $W^\bullet B_Q$.
Equation~\eqref{eq:delta-filtration} says that $\delta$ strictly raises total weight; $\varphi$ also
has positive weight. Consequently
\[
 \gr_W B_Q\cong U\bigl(\gr_\Gamma\g\bigr)
\]
with degreewise completion. To see the identification without imposing an extra normalization on
$Q$, set $\delta=\varphi=0$ in the weight-preserving part of the universal formulas. A universal
expression involving only brackets cannot contribute to the reduced coproduct of a primitive
generator: it would have one primitive input and at least two outputs. Similarly, the commutator of two primitive generators can contain
only one bracket vertex, and its coefficient is fixed by the classical limit. Thus the generators
are primitive with bracket exactly $\mu$. The induced map from the enveloping algebra is an
isomorphism by its triangular PBW form.

The Lie algebra $\gr_\Gamma\g$ is topologically generated by its degree-one part. Hence so is $\gr_W
B_Q$. If $I_Q$ is the augmentation ideal, this implies
\begin{equation}\label{eq:weight-augmentation}
 W^rB_Q=\overline{I_Q^r}.
\end{equation}
Indeed, one inclusion follows from multiplicativity of $W$; the other follows by lifting products of
degree-one generators successively modulo $W^{r+1},W^{r+2},\ldots$ and taking closure.

The following example shows why this filtration need not be a neighborhood basis.

\begin{example}\label{ex:topology}
Let $\g=\prod_{i\geq1}\C e_i$ with zero bracket, cobracket, and curvature, and with its product topology. Then
\[
 B=\prod_{n\geq0}\wh{S^n\g},\qquad
 B/\overline{I^2}\cong\C\oplus\g
\]
as linearly compact vector spaces. This quotient is not discrete, so $\overline{I^2}$ is not open.
Nevertheless the closed augmentation and total-weight filtrations agree. Thus equality of these
filtrations cannot be used to replace the linearly compact topology by the ordinary adic topology.
\end{example}

The equality is sufficient for the convergence and uniqueness arguments. If $B_Q\to D$ is a
finite-dimensional continuous quotient algebra, the image of $I_Q$ is nilpotent. Hence
$\overline{I_Q^N}$ maps to zero for all sufficiently large $N$. A recursion of increasing
augmentation weight therefore stabilizes in every such quotient. Furthermore, a continuous augmented
algebra isomorphism preserves the closed augmentation powers, and hence the closed weight
filtration. When comparing quantum equivalences we use both this filtration preservation and
continuity in the original topology.

\subsection{The recovered classical data}\label{sec:recovery}

Let $B=\End(F)$ be reconstructed from a unipotent category. In the PBW coordinates of
Section~\ref{sec:pbw-reduction}, Theorem~\ref{thm:normal-form} gives continuous maps
\[
 \mu:\ext{2}V\to V,\qquad
 \delta:V\to\ext{2}V,\qquad
 \varphi\in\ext{3}V,
\]
satisfying the Lie quasibialgebra identities. Their positivity gives
\begin{equation}\label{eq:recovered-filtration}
 \begin{split}
 \mu(W^iV,W^jV)&\subset W^{i+j}V,\\
 \delta(W^rV)&\subset\sum_{i+j\ge r+1}W^iV\hc W^jV,\\
 \varphi&\in\ext{3}W^1V.
 \end{split}
\end{equation}
These are the degree calculations in Section~\ref{sec:pbw-reduction}: a bracket may preserve total
weight, whereas a cobracket must raise it.

Let $\g=(V,\mu)$. It is linearly compact and pronilpotent. Its quotients by $W^{N+1}V$ are linearly
compact nilpotent Lie algebras of class at most $N$. To see that each is an inverse limit of
finite-dimensional nilpotent quotients, let $\mathfrak a$ be a linearly compact nilpotent Lie
algebra of class $s$, and let $\lambda\in\mathfrak a^\vee$. Continuity of the bracket means that its
transpose sends $\lambda$ to a finite tensor in $\mathfrak a^\vee\otimes\mathfrak a^\vee$. Hence the
span of all coadjoint translates $\operatorname{ad}_x^*\lambda$ is finite-dimensional. Repeating
this observation shows that
\[
 \operatorname{span}\{\lambda,\operatorname{ad}_{x_1}^*\lambda,
      \ldots,\operatorname{ad}_{x_{s-1}}^*\cdots
                   \operatorname{ad}_{x_1}^*\lambda:
                    x_1,\ldots,x_{s-1}\in\mathfrak a\}
\]
is finite-dimensional and coadjoint-stable; all expressions of length $s$ vanish. Starting with
finitely many functionals gives a finite-dimensional coadjoint-stable space containing them. Its
annihilator is an open Lie ideal. Such ideals are cofinal among open subspaces, proving the
assertion about $\mathfrak a$. Taking the inverse limit also over $N$ proves pronilpotence of $\g$.

Theorem~\ref{thm:normal-form} now identifies $B$, up to continuous isomorphism and normalized twist, with $B_Q(\g,\delta,\varphi)$.

\subsection{Proof of the main theorem}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
The convergence and rigidity arguments of this section construct $\mathcal C_Q$ for every classical
datum. Functoriality and twist compatibility show that it depends only on the classical equivalence
class. Conversely, Section~\ref{sec:reconstruction} reconstructs a complete local quasi-Hopf algebra
from any unipotent category, and Section~\ref{sec:recovery} supplies its classical representative.
This proves surjectivity.

For uniqueness, suppose $(\g_i,\delta_i,\varphi_i)$, $i=1,2$, give tensor-equivalent categories,
and put $B_i=B_Q(\g_i,\delta_i,\varphi_i)$. Reconstruction gives a continuous augmented algebra
isomorphism and a normalized twist relating $B_1$ and $B_2$. The isomorphism preserves the closed
augmentation powers, hence weight by \eqref{eq:weight-augmentation}. The twist does not affect the
associated graded coproduct, so the graded map is a Hopf algebra isomorphism
\[
 U(\gr_\Gamma\g_1)\xrightarrow{\sim}U(\gr_\Gamma\g_2).
\]
It is $U(\alpha)$ for its restriction
$\alpha:\gr_\Gamma\g_1\to\gr_\Gamma\g_2$ to primitives.

Continuous splittings of the lower-central filtrations lift $\alpha$ to a filtered continuous
linear isomorphism $u:\g_1\to\g_2$. Transport the second classical structure along $u$; this does
not assert that $u$ intertwines the original brackets. Choose quantum PBW coordinates inducing PBW
symmetrization on the associated graded via the enveloping-algebra identifications of
Section~\ref{sec:intrinsic}. The graded quantum map is now the identity, so its difference from the
identity raises weight. These PBW coordinates themselves differ from the original symmetric
coordinates of $Q$ by positive changes: their weight-preserving parts are triangular in symmetric
degree with identity leading term.

The normalized twist is positive because its nonconstant part lies in the completed tensor product
of the two augmentation ideals. Thus, after transport by $u$ and the positive PBW changes, the
quantum equivalence is positive for \eqref{eq:lex}. Theorem~\ref{thm:normal-form}\textup{(ii)}
gives a classical equivalence of the transported structures. Composing with $u$ gives a classical
equivalence of the original data.

The constructions are continuous in the original linearly compact topologies. The rank bound of
Section~\ref{sec:compatible-filtration} and the contraction of Lemma~\ref{lem:contraction} justify
passage to the completion. This proves injectivity and completes the classification.
\end{proof}

\section{Fiber functors and examples}\label{sec:consequences}

\subsection{The fiber-functor criterion and Manin pairs}

\begin{proof}[Proof of Corollary~\ref{cor:fiber}]
If \eqref{eq:fiber-criterion} holds, the twist is a Lie bialgebra. Our choice of $Q$ quantizes it to
a Hopf algebra, whose representation category has the usual forgetful tensor fiber functor. Twist
compatibility transports this fiber functor to the original category.

Conversely, a tensor fiber functor reconstructs a coconnected Hopf algebra on the comodule side. Its
Lie-bialgebra dequantization has $\varphi=0$, by the Hopf classification of \cite[Theorem 4.2]{EG}.
Theorem~\ref{thm:classification} then identifies the original datum with this one up to an
isomorphism and a classical twist. Absorb the isomorphism into the notation to obtain
\eqref{eq:fiber-criterion}.
\end{proof}

For finite-dimensional $\g$, there is also a geometric reformulation. A Lie quasibialgebra
determines a quadratic Lie algebra $\mathfrak d$ containing $\g$ as a Lagrangian Lie subalgebra.
Choosing an isotropic vector-space complement to $\g$ gives $\delta$ and $\varphi$; changing that
complement is a classical twist. Hence the finite-dimensional part of \eqref{eq:classification} is
parametrized by isomorphism classes of Manin pairs
\[
 (\mathfrak d,\g),\qquad \g\text{ nilpotent}.
\]
There is no nilpotence requirement on $\mathfrak d$. Criterion~\eqref{eq:fiber-criterion} says that
the Manin pair admits a Lagrangian \emph{Lie-subalgebra} complement, that is, it comes from a Manin
triple. The double/complement description is also the starting point of the construction in
\cite{SS}.

\subsection{A category without a tensor fiber functor}\label{sec:no-fiber}

Let $V$ be a finite-dimensional abelian Lie algebra and let $0\ne\varphi\in\wedge^3V$. Set
\[
 B=\wh{S(V)},\qquad
 \Delta(v)=v\otimes1+1\otimes v,
 \qquad
 \Phi=\exp(-a_3(\varphi)),
\]
with $a_3$ as in Section~\ref{sec:quantization-normalization}. The sign agrees with
\eqref{eq:classical-normalization}. The coproduct is coassociative and $B$ is commutative. Since
$a_3(\varphi)$ is a co-Hochschild $3$-cocycle and all the relevant tensors commute, exponentiating
its additive cocycle identity proves the pentagon. The antipode $S(v)=-v$ works with quasi-antipode
elements $\alpha=\beta=1$: the contractions of an alternating three-tensor under multiplication
vanish.

The finite-dimensional continuous modules form a unipotent tensor category. It has no tensor fiber functor.
In fact, any such functor has an underlying linear functor isomorphic to the forgetful one by
Lemma~\ref{lem:qfiber}. Its tensor structure would therefore give a normalized twist $T$ killing
$\Phi$. Since $B$ is commutative, taking logarithms of \eqref{eq:quantum-twist} would make
$a_3(\varphi)$ a co-Hochschild coboundary. But
\[
 H^3_{\mathrm{coHoch}}(\wh{S(V)})=\wedge^3V,
\]
and this tensor represents a nonzero class. This also agrees directly with
\eqref{eq:fiber-criterion}: here $d_\delta=0$ and the Schouten bracket vanishes, so no twist changes
$\varphi$.

Taking $\dim V=3$ gives such a category. Unlike the Heisenberg curvature in
Example~\ref{ex:heisenberg}, this curvature cannot be removed by a twist.

\subsection{A nonconilpotent cobracket}

Let $L$ be any finite-dimensional Lie algebra, for instance $\mathfrak{sl}_2$, and give $\g=L^*$ the
zero Lie bracket. Let $\delta$ be the transpose of the bracket of $L$, and set $\varphi=0$. Then
$\g$ is nilpotent of class one, although its cobracket is not conilpotent when $L$ is not nilpotent.
The corresponding coconnected Hopf algebra on the comodule side is $U(L)$, as in \cite[Remark~4.3]{EG}. Here conilpotence means that sufficiently long iterates of the cobracket vanish on each
input; for finite-dimensional $L^*$ this is equivalent to nilpotence of $L$. Thus no such condition
can be imposed in the classification.

\subsection{Finite tensor generation}\label{sec:tensor-generation}

Finite tensor generation does not force finite-dimensional classical data. We say that an object
tensor-generates a category if every object is obtained from it and $\one$ using finite direct sums,
tensor products, duals, and subquotients. Closure under arbitrary extensions is not included.

Let $L$ be the free Lie algebra on two generators and let $H=U(L)=\C\langle x,y\rangle$, with $x,y$
primitive. Its finite-dimensional comodule category is unipotent and is tensor-generated by the
direct sum of the two two-dimensional extensions whose matrix coefficients are $1,x$ and $1,y$.
Indeed, the coefficients of tensor powers contain every word in $x,y$, so their coefficient
coalgebras span $H$. The coefficient coalgebra of any finite-dimensional comodule $M$ is therefore
contained in a finite sum $C$ of these coalgebras. Its coaction embeds $M$ into
$C^{\oplus\dim M}$. Each coefficient coalgebra of a tensor power is a quotient of finitely many
copies of that tensor power, by the coefficient maps. Hence $M$ is a subquotient of a finite direct
sum of tensor powers, as required.

Its classical datum has abelian underlying Lie algebra
\[
 \g=L^\vee:=\Hom_{\C}(L,\C),
\]
the full dual of the discrete vector space $L$, with its linearly compact topology, not the
restricted graded dual. Its cobracket is dual to the bracket of $L$. The space $\g$ is
infinite-dimensional, and classical twists do not change the underlying Lie algebra. This proves the
assertion.

This shows that Remark~4.7 of Etingof--Gelaki \cite{EG} is incorrect as stated. The example above disproves its
finite-generation/algebraicity assertion for the general nonbraided Hopf classification of
\cite[Theorem~4.2]{EG}. Indeed, the category is finitely tensor-generated, whereas its classical
additive progroup $G$ has $\operatorname{Lie}(G)=L^\vee$ and coordinate algebra
$\mathcal O(G)=S(L)$. Since $L$ is infinite-dimensional, $S(L)$ is not finitely generated, so $G$
is not an algebraic group of finite type. The identification of the classical datum of $U(L)$ is
already given in \cite[Remark~4.3]{EG}; thus this counterexample is entirely within the Hopf case
and does not depend on Theorem~\ref{thm:classification}.

\subsection{Finite tensor categories}

A category is \emph{finite as an abelian category} if it is equivalent to the category of
finite-dimensional modules over a finite-dimensional algebra. Every finite unipotent tensor
category over $\C$ is equivalent to $\Vec_{\mathrm{fd}}$ by
\cite[Corollary~4.4.2]{EGNO}. That result holds more generally for finite ring categories;
rigidity is not required.

In the present setting there is also a short proof from Lemma~\ref{lem:graded}.
The reconstructed basic algebra $B$ is finite-dimensional and local, and $\gr B$
is a finite-dimensional enveloping algebra. In characteristic zero its primitive Lie algebra
must vanish, by PBW. Hence $B=\C$. This proof uses only the associated graded
calculation, not the classification theorem.

\Needspace{15\baselineskip}
\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}

This paper was written in response to the following prompt by Pavel Etingof:
\begin{quote}
Can you extend the results of \url{https://arxiv.org/pdf/0708.1487} obtaining a classification of
all unipotent tensor categories over $\C$ (i.e., categories whose only simple object is $\one$) in
terms of (nilpotent) Lie quasibialgebras. The paper above does the special case of bialgebras using
the theory quantization of Lie bialgebras of Etingof-Kazhdan (it classifies coconnected Hopf
algebras). The extension should be based on the works \url{https://arxiv.org/pdf/0804.0496} and
\url{https://arxiv.org/abs/1304.6382} , answering positively the question of Drinfeld on whether
every Lie quasibialgebra can be quantized.
\end{quote}

\Needspace{7\baselineskip}
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}

\bibitem{EG}
P.~Etingof and S.~Gelaki,
\emph{Quasisymmetric and unipotent tensor categories},
Math.~Res.~Lett.\ \textbf{15} (2008), no.~5, 857--866;
\href{https://arxiv.org/abs/0708.1487v2}{arXiv:0708.1487v2}.

\bibitem{EGNO}
P.~Etingof, S.~Gelaki, D.~Nikshych, and V.~Ostrik,
\emph{Tensor Categories}, Mathematical Surveys and Monographs, vol.~205,
American Mathematical Society, Providence, RI, 2015.
\href{https://math.mit.edu/~etingof/egnobookfinal.pdf}{Author's final version}.

\bibitem{EH}
B.~Enriquez and G.~Halbout,
\emph{Quantization of quasi-Lie bialgebras},
\href{https://arxiv.org/abs/0804.0496v3}{arXiv:0804.0496v3} (2008).

\bibitem{SS}
\v{S}.~Sak\'alo\v{s} and P.~\v{S}evera,
\emph{On quantization of quasi-Lie bialgebras},
\href{https://arxiv.org/abs/1304.6382v2}{arXiv:1304.6382v2} (2013).

\bibitem{EE}
B.~Enriquez and P.~Etingof,
\emph{On the invertibility of quantization functors},
J.~Algebra \textbf{289} (2005), no.~2, 321--345;
\href{https://arxiv.org/abs/math/0306212}{arXiv:math/0306212}.

\bibitem{Sh}
B.~Shoikhet,
\emph{Tetramodules over a bialgebra form a 2-fold monoidal category},
preprint, \href{https://arxiv.org/abs/1202.1938}{arXiv:1202.1938} (2012).

\bibitem{Sa}
P.~Saracco,
\emph{Coquasi-bialgebras with preantipode and rigid monoidal categories},
Algebr.~Represent.~Theory \textbf{24} (2021), 55--80;
\href{https://arxiv.org/abs/1611.06819v3}{arXiv:1611.06819v3}.

\end{thebibliography}
\end{document}